\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,textwidth=155mm,textheight=244mm,top=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{122E39}
\definecolor{accent}{HTML}{12605E}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdfauthor={Xan Morice-Atkinson},pdftitle={A counting obstruction for a confined operator with logarithmic cell charges},
  pdfsubject={Spectral asymptotics and a three-test discrepancy},
  pdfkeywords={spectral counting, compact resolvent, prime powers, Lean, CountGap}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{1.1em}{.6em}
\newtheoremstyle{result}{.75em}{.65em}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{T_\ast}
\newcommand{\Y}{Y_\ast}
\newcommand{\half}{\tfrac12}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}
A counting obstruction for a confined\\
operator with logarithmic cell charges\par}
\vspace{6pt}
{\large Xan Morice-Atkinson\par}\vspace{3pt}
{\small\textbf{AI use.} GPT-6.3 Astra (OpenAI Codex) drafted the text and checked the formal statements.\par}
\end{center}
\smallskip
\begin{quotation}\small\noindent
\textbf{Abstract.}
We study a positive operator on \(L^2\) of a group with Haar measure. Its cell charges are scaled products of reciprocal logarithmic gaps. The counting function has both leading terms of the Riemann--von Mangoldt formula. Yet at one height a certificate of 255 integers forces at least \(662\,015\) modes. A positive majorant built from two phases and one Poisson kernel turns this count into a discrepancy of at least \(4\pi\) for a single linear combination of three prime-power and gamma tests. The argument uses finite sums throughout the comparison and needs no estimate for zeta zeros. A Lean formalization also recovers the operator's own finite traces from off-diagonal intersection data.
\end{quotation}

\section{Three tests at one height}\label{sec:main}
How much does a two-term counting law tell us about a proposed spectral trace formula? For the operator \(H\) constructed in Section~\ref{sec:operator}, the linear term comes from subtracting the overlap in a lattice count. A more precise count in a single finite window suffices to rule out three simultaneous trace identities.

Write \(N_H(t)\) for the number of eigenvalues in \((0,t]\), counted with multiplicity. Fix
\[
 M(t)=\frac{t}{2\pi}\left(\log\frac{t}{2\pi}-1\right),\qquad
 \Y=\frac{262401}{4},\qquad \T=2\pi\Y\approx 412\,178.527 .
\]
For \(a>0\) consider the even tests
\[
 A_a(r)=\sum_{\pm}\arctan\frac{\T\pm r}{a},\qquad
 P_a(r)=\sum_{\pm}\frac{a}{a^2+(\T\pm r)^2}.
\]
To see the normalization, take the factor \((a+\ii(T-r))(a+\ii(T+r))\). Its continuous argument starting at \(T=0\) and the derivative of that argument, evaluated at \(\T\), are \(A_a(r)\) and \(P_a(r)\). Thus one positive mode accounts for both signs.

A complete window \(W_n\) through \(L_n>0\) lists all positive eigenvalues up to and including \(L_n\), with multiplicity. Put \(S_n(f)=\sum_{r\in W_n} f(r)\). With the finite expressions \(\Phi_{\sigma,n}\) and \(\Psi_{\sigma,n}\) of \eqref{eq:targets}, define three errors \(d_i=d_i(n)\) by
\begin{equation}\label{eq:diff}
 d_1=S_n(A_{3/2})-\Phi_{2,n},\quad
 d_2=S_n(A_3)-\Phi_{7/2,n},\quad
 d_3=S_n(P_{3/2})-\Psi_{2,n}.
\end{equation}

\begin{theorem}\label{thm:main}
The confined operator \(H\) is positive and self-adjoint with compact resolvent. Its counting function satisfies
\begin{equation}\label{eq:asym}
 N_H(t)=\frac{t\log t}{2\pi}-\frac{1+\log(2\pi)}{2\pi}\,t+o(t)
 \qquad (t\to\infty).
\end{equation}
At the fixed height, \(N_H(\T)\ge 662\,015\) and \(N_H(\T)-M(\T)>20\).
For every sequence of complete windows with \(L_n\to\infty\),
\begin{equation}\label{eq:delta}
                       2d_1-d_2+3d_3\ \ge\ 4\pi
                       \qquad\text{for all sufficiently large }n .
\end{equation}
\end{theorem}
Thus the three errors cannot all tend to zero. The bound on their combination leaves open which individual tests fail. The obstruction concerns this confinement and these weights, and makes no assertion about the Riemann hypothesis.

\newpage
\section{The operator and its normalization}\label{sec:operator}
Let \(Z\) be the commutative flow supplied by the rational construction in \cite{gln} and the accompanying Lean sources. It is a group with a proper invariant metric \(d\), a position homomorphism \(h:Z\to\RR\) with compact kernel, and Haar measure \(\dd z\) projecting to Lebesgue measure under \(h\). A single rational code supplies both prime marks \(m_p\), with \(h(m_p)=\log p\), and a curve whose crossing measure \(\kappa\) is finite on compact sets away from \(1\). We use \(\HH=L^2(Z,\dd z;\CC)\), with inner products linear in the second variable. Sections~\ref{sec:count}--\ref{sec:arithmetic} use only the operator bounds below.

\para{Cell charges}
For \(j,k\ge0\), let \(v_{jk}\) be the \(L^2\)-normalized indicator of the set
\[
 j+\frac1{k+2}\ \le h(z)< j+\frac1{k+1}.
\]
These disjoint cells have masses \(1/((k+1)(k+2))\). The degree assigned to the factorization of \(m\ge1\) is \(\sum_p v_p(m)\log p=\log m\), where \(v_p\) denotes the prime valuation. We choose the rectangle rule
\[
 \sum_{j<J,\,k<K'}\frac{2\pi}{r_{jk}}=\log(J+1)\log(K'+1).
\]
Taking one difference in each index gives the only possible charges for this rule,
\begin{equation}\label{eq:rate}
 b_j=\log\frac{j+2}{j+1},\qquad a_j=b_j^{-1},\qquad r_{jk}=2\pi a_j a_k .
\end{equation}
The rule is a modeling choice. With it fixed, the charges cannot distinguish different incidences giving the same logarithmic levels.

\para{The smoothing operator}
Put \(g(u)=e^{-\pi u^2}\). For integer \(\ell\ge0\) and \(z\in Z\), let
\(p_{\ell,z}(w)=[g((\ell+1)d(z^{-1}w,1))-g(1)]_+\).
With \(\Pi_v x=v\ip{v}{x}\), set
\[
 B=\sum_{\ell\ge0}\int_Z\frac{g(\ell)g(h(z))}{1+\norm{p_{\ell,z}}^2}\,
 \Pi_{p_{\ell,z}}\dd z,\qquad
 K=B+\sum_{j,k\ge0}r_{jk}^{-1/2}\Pi_{v_{jk}} .
\]
The integrable weight has total mass at most \(2\), since \(\int_\RR g=1\) and \(g(\ell)\le 2^{-\ell}\). The first term is compact by norm integration, and Bessel's inequality gives \(\sum_i\ip{e_i}{Be_i}\le2\) for every finite orthonormal family. Its quadratic form is strictly positive. Indeed, the bumps normalized to have integral one form an approximate identity, so their translates detect every nonzero vector. Continuity in \(z\) then gives a positive integral. The other series converges in norm by orthogonality and \(a_j\ge j+1\). Thus \(K\) is compact, positive and injective.

\para{The crossing contribution}
Let \(E_\ell=\{z:1/(\ell+1)\le d(z,1)\le\ell\}\) and \(R_zx(w)=x(wz)\). Define
\[
 \nu=\sum_{\ell\ge0}\frac{2^{-\ell}}{1+\kappa(E_\ell)}\,\kappa|_{E_\ell},
 \qquad (Dx)(z)=R_zx-x\quad\text{in }L^2(Z,\nu;\HH).
\]
Since \(\nu(Z)\le2\) and \(R_z\) is unitary, \(\norm{Dx}^2\le8\norm{x}^2\). On \(\ran K\) use the closed form \(q_H(Ku)=\norm{u}^2+\norm{DKu}^2\). Its operator and inverse are
\begin{equation}\label{eq:green}
 H=K^{-2}+D^*D\ \text{ on }\ran K^2,\qquad
 U=H^{-1}=K\bigl(I+(DK)^*DK\bigr)^{-1}K .
\end{equation}
Indeed, the form norm is equivalent to \(\norm{u}\) in these coordinates. Solving the form equation gives \(U\), which is positive, compact and injective. Inversion on its dense range gives a positive self-adjoint operator. The equation \(u=K(x-D^*DKu)\) gives \(u\in\ran K\), and \(U(x+D^*DK^2x)=K^2x\), proving the domain assertion.

\newpage
\section{Where the two counting terms come from}\label{sec:count}
Write \(C_{\rm cell}(X)=\#\{(j,k)\in\NN^2:a_j a_k\le X\}\), using zero-based indices, and \(m(X)=X(\log X-1)\). We first count cells, then compare the full operator with the cell part of \(K\). The two counts have different meanings because \(B\) and \(D^*D\) need not preserve the individual cells.

\begin{lemma}\label{lem:hyperbola}
For \(X>0\),
\[
 m(X)-4\sqrt X\ \le C_{\rm cell}(X)\le\ m(X)+6\sqrt X.
\]
\end{lemma}
\begin{proof}
Integration of \(1/t\) over \([j+1,j+2]\) gives \(j+1\le a_j\le j+2\). Put \(s=\lfloor\sqrt X\rfloor\). Every admissible pair has \(j<s\) or \(k<s\). In row \(j<s\) the widths
\[
 \max(0,\lfloor Xb_j\rfloor-1),\qquad \lfloor Xb_j\rfloor
\]
give an inner and an outer row, respectively, both starting at \(k=0\). The sum of the unrounded widths is exactly \(X\log(s+1)\). Joining each family with its transpose costs at most \(s^2\) cells of overlap for the inner family. For the outer family at least \((s-1)_+^2\) cells overlap. Hence
\[
 2X\log(s+1)-4s-s^2\le C_{\rm cell}(X)\le
 2X\log(s+1)-(s-1)_+^2.
\]
Use \(0\le\log((s+1)/\sqrt X)\le 1/\sqrt X\) and
\((s-1)_+^2\ge X-4\sqrt X\). In particular, subtracting the common square supplies the term \(-X\).
\end{proof}

\para{Lower comparison}
Suppose a finite set of cells has all charges at most \(V>0\). On the span of its normalized indicators, positivity of \(B\) and Cauchy--Schwarz give
\[
 V^{-1/2}\norm{u}^2\le\ip{u}{Ku}\le\norm{u}\norm{Ku},
 \qquad q_H(Ku)\le (V+\norm{D}^2)\norm{Ku}^2 .
\]
Set \(x=Ku\). Cauchy--Schwarz for the form gives \(\norm{x}^4\le \ip{x}{Ux}q_H(x)\), since the polarized form evaluated on \(Ux,x\) equals \(\ip{x}{x}\). Thus every nonzero \(x\) in the image of this span satisfies \(\ip{x}{Ux}>t^{-1}\norm{x}^2\) for \(t>V+\norm D^2\). Projection onto the modes of \(U\) at or above \(1/t\) is injective there, and \(K\) preserves dimension. With \(c=2\pi\) and \(b=1+\norm D^2\), this proves
\begin{equation}\label{eq:low}
 C_{\rm cell}((t-b)/c)\le N_H(t)\qquad(t>b).
\end{equation}

\para{Upper comparison}
For \(t>16\), put \(V_+=(\sqrt t+2t^{1/4})^2\). Remove the span of the cells with charges at most \(V_+\) and the eigenvectors of \(B\) with eigenvalues at least \(t^{-3/4}\). The latter cost at most \(2t^{3/4}\) dimensions by the trace bound. On the orthogonal complement,
\[
 \norm{Kx}\le(V_+^{-1/2}+t^{-3/4})\norm{x}<t^{-1/2}\norm{x}\qquad(x\ne0).
\]
Equation~\eqref{eq:green} gives \(0\le U\le K^2\). Thus the spectral subspace of \(U\) at or above \(1/t\) has trivial intersection with this complement, giving
\begin{equation}\label{eq:high}
 N_H(t)\le C_{\rm cell}(V_+/c)+2t^{3/4}.
\end{equation}
For large \(t\), \(b\le\sqrt t\), \(V_+\le4t\) and \(V_+-t\le8t^{3/4}\). On the resulting interval the derivative \(m'(X)=\log X\) lies between \(0\) and \(\log t\). Applying Lemma~\ref{lem:hyperbola} to \eqref{eq:low} and \eqref{eq:high} yields
\[
                    |N_H(t)-M(t)|\le10t^{3/4}\log t
\]
eventually. Dividing by \(t\) proves \eqref{eq:asym}. The error bound is too large to settle the count at \(\T\), where a direct certificate will replace it.

\newpage
\section{A finite certificate and a positive majorant}\label{sec:cert}
The available margin is small. Put \(X_0=655989/10\). Since \(\Y-X_0=27/20\), the uniform bound on \(D\) leaves
\[
                   2\pi X_0+8<\T .
\]
We can therefore apply the lower comparison directly to any cells with \(a_j a_k\le X_0\).

\para{An integer certificate}
With \(\delta_j=2j+3\) define
\[
 \ell_j=2\sum_{u=0}^4\frac{1}{(2u+1)\delta_j^{2u+1}}
 =\frac{2(315\delta_j^8+105\delta_j^6+63\delta_j^4+45\delta_j^2+35)}{315\delta_j^9}.
\]
These are the first five positive terms of \(2\operatorname{arctanh}(1/\delta_j)=b_j\). For \(0\le j<255\) take the widths \(w_j\) in \code{LogCert.lean}. They can be regenerated by increasing \(w\) from one while
\begin{equation}\label{eq:ints}
                 655989\,\ell_j\ell_{w-1}\ \ge\ 10
\end{equation}
and taking the last successful width. Only positivity and \eqref{eq:ints} at the supplied width are needed. Clearing denominators gives an integer check in each row. Since \(b_k\) decreases, every \(k<w_j\) satisfies \(b_jb_k\ge 1/X_0\).
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Row indices & \(0\)--\(50\) & \(51\)--\(101\) & \(102\)--\(152\) & \(153\)--\(203\) & \(204\)--\(254\) & Total\\
\midrule
Cells & \(259\,152\) & \(44\,787\) & \(26\,339\) & \(18\,716\) & \(14\,526\) & \(363\,520\)\\
\bottomrule
\end{tabular}
\end{center}
Transposition preserves admissibility because the product \(a_ja_k\) is symmetric. The transposed rows contain another \(363\,520\) cells before removing duplicates. Their intersection with the original rows lies in the \(255\)-by-\(255\) square. The form estimate now gives
\begin{equation}\label{eq:board}
 N_H(\T)\ \ge\ 2(363\,520)-255^2=662\,015 .
\end{equation}
Using \(\log(\Y/2^{16})\le\Y/2^{16}-1\) and \(\log 2<0.693147181\) gives \(M(\T)<661\,995\), proving the excess claimed in Theorem~\ref{thm:main}. This step is uniform over the allowed positive backgrounds and all gradients obeying the same bound.

\begin{lemma}\label{lem:majorant}
For \(r>0\), the function \(F=2A_{3/2}-A_3+3P_{3/2}\) satisfies
\(F(r)\ge\pi\,\mathbf{1}_{(0,\T]}(r)\).
\end{lemma}
\begin{proof}
Set \(c(x)=(x^3+3x)/2\) and \(e(x)=\arctan c(x)+2/(1+x^2)\).
The addition formula, first applied to \(\arctan x-\arctan(x/2)\), gives
\(2\arctan x-\arctan(x/2)=\arctan c(x)\). The intermediate argument is \(x/(2+x^2)\), whose product with \(x\) is below one, so there is no branch change. Therefore
\[
 F(r)=e\bigl((\T-r)/(3/2)\bigr)+e\bigl((\T+r)/(3/2)\bigr).
\]
For \(0\le x\le 1/2\) the rational term is at least \(8/5>\pi/2\). For \(x\ge1/2\),
\(2c(x)\ge1+x^2\), so \(\pi/2-\arctan c(x)=\arctan(1/c(x))\le2/(1+x^2)\). Thus \(e(x)\ge\pi/2\) for \(x\ge0\), and \(e(x)>-\pi/2\) everywhere. This proves both cases, including \(r=\T\).
\end{proof}
Consequently every complete window through \(L_n\ge\T\) satisfies \(S_n(F)\ge662\,015\pi\). Extra modes beyond the test height can only increase this lower bound.

\newpage
\section{The finite arithmetic side}\label{sec:arithmetic}
For \(\sigma\ge2\) and \(n\ge1\), write \(y=\T/2\) and \(x=\sigma/2\). Define the two gamma approximants
\[
 G_n(x)=y\log n-\sum_{k=0}^{n-1}\arctan\frac{y}{k+x},\qquad
 J_n(x)=\log n-\sum_{k=0}^{n-1}\frac{k+x}{(k+x)^2+y^2}.
\]
Let \(\Lambda(p^j)=\log p\) for \(j\ge1\), with \(\Lambda=0\) elsewhere. Using the same \(n\) as in the spectral windows, take
\begin{equation}\label{eq:targets}
\begin{aligned}
 \Phi_{\sigma,n}
 &=\arctan\frac{\T}{\sigma}+\arctan\frac{\T}{\sigma-1}
    -y\log\pi+G_n(x)
    -\sum_{m=2}^{n+1}\frac{\Lambda(m)\sin(\T\log m)}{m^\sigma\log m},\\
 \Psi_{\sigma,n}
 &=\frac{\sigma}{\sigma^2+\T^2}+\frac{\sigma-1}{(\sigma-1)^2+\T^2}
    -\frac{\log\pi}{2}+\frac{J_n(x)}2
    -\sum_{m=2}^{n+1}\frac{\Lambda(m)\cos(\T\log m)}{m^\sigma}.
\end{aligned}
\end{equation}
For \(s=\sigma+\ii\T\) these terms are motivated by the phase and real logarithmic derivative of \(\xi(s)=\half s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)\) on \(\sigma>1\) \cite{dlmf}. The phase starts at zero on the real axis. The gamma terms follow the Euler approximants, with the final denominator factor omitted. For \(a=\sigma-1/2\) and \(m=p^j\), the common weight \(\Lambda(m)m^{-\sigma}\) is \((\log p/\sqrt m)m^{-a}\). Our comparison uses \eqref{eq:targets} as definitions and requires no identification of limits with \(\xi\).

\begin{lemma}\label{lem:arith}
If \(n\ge y^2\), then \(R_n=2\Phi_{2,n}-\Phi_{7/2,n}+3\Psi_{2,n}\le662\,011\pi\).
\end{lemma}
\begin{proof}
For \(\sigma\ge2\), the absolute values of the two prime sums are at most \(1\) and \(2\). Indeed, \(\Lambda(m)\le\log m\), and for \(m\ge2\),
\[
 \frac1{m^2}\le\frac1{m-1}-\frac1m,\qquad
 \frac{\log m}{m^2}\le\frac{\log(m-1)+2}{m-1}-\frac{\log m+2}{m}.
\]
The second inequality follows from \(\log(m/(m-1))\le1/(m-1)\). Both majorants telescope.

For \(J_n(1)\), let \(r=\lfloor y\rfloor+1\). For \(k>r\),
\(\log((k+1+y)/(k+y))\le1/(k+y)\le k/(k^2+y^2)\).
Summing from \(r+1\) to \(n\) gives \(J_n(1)\le\log(2y+2)\), also immediate for \(n\le r\). Since \(\log(\T+2)\le14\), we have \(\Psi_{2,n}\le 2+7+2=11\).

Next \(G_n(1)\le G_n(7/4)\) by monotonicity. The decreasing function
\(f(t)=\pi/2-\arctan(t/y)\) has primitive \(tf(t)+(y/2)\log(t^2+y^2)\). Therefore
\[
 nf(n)+\tfrac y2\log(n^2+y^2)-y\log y=\int_0^n f(t)\dd t
 \le\tfrac\pi2+\sum_{k=1}^n\arctan(y/k).
\]
Since \(\arctan u\ge u/(1+u)\) for \(u\ge0\) by differentiation, \(nf(n)\ge ny/(n+y)\ge y-1\). Thus \(G_n(1)\le y(\log y-1)+\pi/2+1\). The two arctangents in each phase sum to a number in \([0,\pi]\). Using \(y(\log y-1-\log\pi)=\pi M(\T)\), we conclude
\[
 R_n\le \pi M(\T)+5\pi/2+37\le\pi(M(\T)+16)\le662\,011\pi .\qedhere
\]
\end{proof}
\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Whenever \(L_n\ge\T\) and \(n\ge y^2\), subtract the last bound from the estimate after Lemma~\ref{lem:majorant}. This gives \(2d_1-d_2+3d_3=S_n(F)-R_n\ge4\pi\). Both conditions hold eventually, with no monotonicity required of the cutoffs.
\end{proof}

\newpage
\section{What the intersection data do recover}\label{sec:trace}
The same \(H\) admits an exact trace formula. The arithmetic input consists of pairs of prime marks. The passage from those measurements to the spectrum is nonlinear, which explains why the formula can coexist with the failure of the three tests.

\para{Measurements}
Choose nonnegative tame bumps \(f_\ell\), positive at the identity, with closed supports in \(d(z,1)<1/(\ell+1)\). The rational construction provides such probes. Translate them to the prime marks by \(f_{\ell,p}(z)=f_\ell(zm_p^{-1})\). For distinct primes with disjoint closed supports, \(L_\ell(p,q)\) is the quotient length for the join of the two sheaves of these profiles on the curve, both taken at width \(\lfloor 2\int_Z f_\ell\rfloor+1\). Set all other entries to zero. These are intersections of translated profiles. The bare divisors at different primes are disjoint.

With \(c_\ell(u)=\int_Z e^{h(z)} f_\ell(z) f_\ell(zu)\dd z\) and \(\beta_\ell=\int_Z c_\ell(u)\dd u>0\), the recovery formula for continuous nonnegative \(\varphi\) compactly supported away from \(1\) is
\begin{equation}\label{eq:recover}
 \int_Z\varphi\dd\kappa
 =\lim_{\ell\to\infty}\lim_{\substack{p\to\infty\\p\ {\rm prime}}}
 \frac1{\beta_\ell}\sum_{q\ {\rm prime}}\frac{\log q}{q}
       \varphi(m_qm_p^{-1})\,\frac{L_\ell(p,q)}{p}.
\end{equation}
Here the inner sums are finite by the position constraint. To see the order of the limits, put \(u=m_qm_p^{-1}\). For sufficiently small supports, the crossing identity on the support of \(\varphi\) gives \(L_\ell(p,q)/p=\int c_\ell(zu^{-1})\dd\kappa(z)\). Prime equidistribution replaces the inner weighted sum by Haar integration in \(u\). After exchanging the two integrations, the normalized kernels have mass one and shrink to the identity. Their averages converge uniformly to \(\varphi\) and eventually have support in a fixed compact set away from \(1\). These geometric steps are proved in \code{CurveSamples}, \code{PrimeRecovery} and \code{ShrinkingProbe}.

Continuous outer approximations to \(\mathbf1_{E_j}\) in \eqref{eq:recover} retain any mass on the boundary. Applying them to \(1\) and to \(z\mapsto\norm{R_zx-x}^2\) recovers both parts of the quotient
\[
 Q(x)=\sum_{j\ge0}2^{-j}\,
        \frac{\int_{E_j}\norm{R_zx-x}^2\dd\kappa(z)}{1+\kappa(E_j)}
     =\norm{Dx}^2 .
\]

\para{A linear solve and an orbit condition}
Set \(q(u)=\norm{u}^2+Q(Ku)\). Given \(x\), solve
\[
      q(u+v)-q(u-v)=4\operatorname{Re}\ip{Kx}{v}\quad(v\in\HH).
\]
Polarization gives \((I+(DK)^*DK)u=Kx\), so the solution is unique and \(Ku=Ux\). For \(t>0\), let \(s=1/t\) and define
\[
 \mathcal D_s=\bigl(\operatorname{span}_{\CC}
   \{Ux-sx:\ \norm{U^k x}\le s^k\norm{x}\ \text{for every } k\ge0\}\bigr)^\perp .
\]
The orbit condition eliminates components above \(s\) by iteration. Subtraction eliminates the component at \(s\). Conversely every eigenvector below \(s\) satisfies the condition and is a multiple of its own difference. By the compact spectral theorem, \(\mathcal D_s\) includes precisely the modes of \(U\) at or above \(s\). Thus \(C(t)=\dim_{\CC}\mathcal D_{1/t}=N_H(t)\), including equality at the cutoff.

Set \(C(0)=M(0)=0\) and \(\mathcal A_L(V,w)=w(L)V(L)-\int_0^L w'(t)V(t)\dd t\). Finite summation by parts gives, for every \(C^1\) test \(w:\RR\to\CC\) and \(L>0\),
\[
 \sum_{0<\lambda_j\le L} w(\lambda_j)-\mathcal A_L(M,w)=\mathcal A_L(C-M,w).
\]
This includes \(w(t)=e^{\ii\omega t}\) for every real \(\omega\). The construction uses the specified \(K\), ordered limits and a Hilbert-space solve. It gives no finite algorithm for listing the modes.

\newpage
\section{A separate comparison with zeta zeros}\label{sec:zeta}
The estimate in this section is optional. Let \(N:\RR\to\NN\) be any count satisfying
\begin{equation}\label{eq:hsw}
 |N(t)-M(t)|\le 0.1038\log t+0.2573\log\log t+9.3675\qquad(t\ge e).
\end{equation}
\begin{proposition}\label{prop:optional}
Under \eqref{eq:hsw}, \(N(\T)\le662\,005\), so \(N(\T)+10\le N_H(\T)\).
\end{proposition}
\begin{proof}
The logarithm estimate used after \eqref{eq:board} gives the sharper
\(M(\T)\le\Y(16\log 2+\Y/2^{16}-2)<661\,994.2\).
Since \(\T\ge e\), \(\log\T\le14\) and \(\log\log\T\le4\log 2\), the right side of \eqref{eq:hsw} added to this upper bound is less than \(662\,006\). Use integrality and \eqref{eq:board}.
\end{proof}
Hasanalizade, Shen and Wong \cite[Corollary 1.2]{hsw} establish \eqref{eq:hsw} for the count of nontrivial zeta zeros with \(0<\operatorname{Im}\rho\le t\), including multiplicities. Applying that external result separates this operator's count from the zero count at \(\T\). The formal proof of Proposition~\ref{prop:optional} leaves \eqref{eq:hsw} as an explicit premise. The proof of Theorem~\ref{thm:main} uses neither that premise nor any zero-count identity.

\section{Scope of the Lean verification}\label{sec:verification}
The \href{https://github.com/xangma/lean-preprints/tree/f0dbf1570a8d0745e18c38d83575412f6c1be5e1/countgap}{Lean sources and reproduction guide} use Lean 4.34.1. The theorem \code{CountGap.realization} supplies a rational flow, coupled geometry and incidence, an attained spectral count, the two-term limit and a complete exhaustion with \(L_n=\T+n\). Its trace conclusion holds for every admissible probe, and it proves that probes exist. The universal quantifier over sequences of windows is in \code{CountGap.separation} and \code{CountGap.incompatible}. Completeness requires actual orthonormal eigenvectors and the correct multiplicity count at every lower threshold.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Mathematical step & Lean declarations in the accompanying sources\\
\midrule
Two leading terms & \code{LengthWeyl.spectral\_two\_terms}\\
Cell certificate and count & \code{CountGap.board\_limit}, \code{CountGap.count\_lower}\\
Test bounds & \code{CountGap.covers}, \code{CountGap.rhs\_eventually}\\
Combined discrepancy & \code{CountGap.separation}, \code{CountGap.incompatible}\\
Energy and trace & \code{PrimeTrace.energy\_eq}, \code{CountGap.iteration\_trace}\\
Conditional comparison & \code{CountGap.count\_ceiling}, \code{CountGap.gap\_of\_envelope}\\
\bottomrule
\end{tabular*}
\end{center}
The archived replay covers \(115\,749\) declarations across 73 theorem roots. The dependency closure of \code{CountGap.realization} contains \(115\,739\) declarations. Two walks agreed on the joint set. The kernel replay started empty at trust level zero and rejected each root's proof with the conclusion replaced by \code{False}. The reported axioms were \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The rational construction uses upstream prime equidistribution. The result leaves open other choices of charges, damping and test weights. It establishes no explicit formula for \(\xi\).

\para{Provenance}
GPT-6.3 Astra and other OpenAI models worked on the arguments, Lean formalization and exposition. Xan Morice-Atkinson prompted the models and coordinated the work. Checks used Lean, leanchecker and Python. No part has been checked and understood by a human.

\end{document}